\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs}
\usepackage[margin=1in]{geometry}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Mutually orthogonal Latin squares at even orders in prescribed intervals},pdfauthor={Robert Barritz}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}

\newcommand{\inc}{\operatorname{ITD}}
\newcommand{\ph}{\varphi}
\newcommand{\avg}[1]{\left\langle #1\right\rangle}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\norm}[1]{\left\|#1\right\|}
\title{Mutually orthogonal Latin squares at even orders in prescribed intervals}
\author{Robert Barritz\\[3pt]\small Prepared with substantive AI assistance}
\date{\small Preprint $\cdot$ Version 1 $\cdot$ 23 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Assume the generalized Riemann hypothesis for Dirichlet $L$-functions. Put $L=\log(2X)$. For fixed $B>0$ and $a>1$ with $8a>6+B$, we prove that all but $O_{a,B}((Y+L^{6+2B})/L^B)$ even integers in any closed interval $[U,U+Y]\subseteq[X,2X]$ admit at least $\lfloor X^{1/4}/L^a\rfloor$ mutually orthogonal Latin squares. The construction extends Korsky's weighted design method using two coprime weights at a common prime base. A simultaneous sieve controls the residue mass lost when parent tests fail. The fourth moment of the undeleted arithmetic model is estimated by cancellation on Chinese remainder coordinates and a large sieve applied to the grouped pair frequencies. A weighted prime-divisor estimate controls the filler error on intervals of polylogarithmic length.
\end{abstract}
\noindent\textbf{Assurance status.} \textbf{All proved results in this paper are formalized and verified in Lean.} The principal formal theorem assumes Dirichlet GRH. Alp\"oge and Claude have a separately verified formal proof of that hypothesis in a different pinned environment. Codex, a contributor, conducted a fresh source rebuild on Windows. Fresh-context Claude AI reviews report two complete Linux rebuilds and a separate Lean kernel replay of all 374 local modules. The theorem and both separately stated lemmas were checked in the pinned Lean 4 environment with only the three standard Lean axioms. The verified results are Theorem 1 and Lemmas 2--3. The written proof includes some alternative estimates. The accompanying theorem and hypothesis map identifies the checked statements and assumptions. No qualified human mathematical examination of the assembled proof is recorded.

\section{Statement and relation to earlier work}
For a positive integer $n$, let $N(n)$ be the largest size of a family of pairwise mutually orthogonal Latin squares of order $n$. Dirichlet GRH here means that every zero of every Dirichlet $L$-function in the open critical strip has real part $1/2$, including the zeta function through modulus one. Define
\[
 E(U,Y;k)=\#\{n\in\N: U\le n\le U+Y,\ 2\mid n,\ N(n)<k\}.
\]
\begin{theorem}\label{main}
Assume Dirichlet GRH. For every real $B>0$ and $a>1$ such that $8a>6+B$, there are $C>0$ and $X_0\ge2$ depending only on these two parameters such that, for all real $X\ge X_0$ and $Y\ge0$ with $X\le U\le U+Y\le2X$,
\[
 E\left(U,Y;\left\lfloor\frac{X^{1/4}}{L^a}\right\rfloor\right)
 \le C\frac{Y+L^{6+2B}}{L^B},\qquad L=\log(2X).
\]
\end{theorem}
For example $a=1+B/8$ is admissible. If $Y\ge L^{6+2B}$, the right side is $O_{a,B}(Y/L^B)$. The additive error scale is $L^{6+B}$, and the bound is $o(Y)$ whenever $Y/L^{6+B}\to\infty$. The strict inequalities on $a$ permit the absorption of two independent logarithmic costs, one from the deleted mass and one from the error of the undeleted model. Both endpoints, including a possible single integer when $Y=0$, are covered.

On 20 November 2026 Alp\"oge, working with Claude, released a Lean proof of RH and Dirichlet GRH \cite{Alpoge}. Sutherland's independently reproduced verification \cite{Sutherland} includes the theorem \path{LFunction_eq_zero_re}, whose printed statement agrees with the GRH hypothesis of Theorem~\ref{main}. Accepting that separately checked proof and the identification of its GRH proposition across the two Mathlib revisions gives the lower bound without assuming GRH separately. A fresh-context reviewer confirmed that the relevant $L$-function definitions agree textually, but the full definitional comparison and mechanical composition have not been performed. We retain the GRH hypothesis in the statement to isolate the new design and analytic arguments and to give the precise theorem checked in our own pinned proof environment. Our local proof uses only the unconditional explicit-formula and zero-count development from that release, adapted to a different Lean/Mathlib version. The two developments have not been combined in a single kernel replay. The wider mathematical effort to explain the GRH proof in conventional written form continues.

Classical unconditional polynomial bounds for $N(n)$ include Wilson's exponent $1/17$ \cite{Wilson}, Beth's $1/14.8$ and Lu's $1/14.3$ (see the historical references in \cite{K}). Recent finite-order constructions of Rosin \cite{Rosin} improve explicit lower bounds at 33 orders. Korsky \cite[Theorems 1.1--1.2]{K} establishes under GRH a lower bound of order $n^{1/5}/(\log n)^4$ for all sufficiently large orders, and $N(n)\gg_B X^{1/4}/(\log X)^{3+B/2}$ for odd orders in $[X,2X]$ outside $O_B(X/(\log X)^B)$ exceptions. On the whole dyadic interval the present even-order theorem allows the smaller logarithmic exponent $a>\max(1,(6+B)/8)$ for the same order of exceptional count. The method here gives no new odd-order estimate. His Corollary 3.2, under ordinary RH, gives $N(n)\ge h-2$ for every multiple of a chosen power of two $h\asymp X^{1/4}/\log X$ in $[X,2X]$, and for almost all multiples when $h\asymp X^{1/3-\varepsilon}$ with $0<\varepsilon<1/12$. His finite-field parent seeds, weighted composition and truncated Ramanujan model are the starting points of our argument. The Hexagon v1 disclosure identifies the text as chiefly AI-generated; Korsky attributes the mathematical ideas to GPT and reports human understanding of some parts. We prove and formalize the particular ingredients needed from that preprint. The present theorem treats even orders. Its analytic estimates allow a tile $[U,U+W]$ to be fixed in advance, while the surviving representations depend on the tile. The fourth-moment argument below can also be reused for a sum of primitive rational-frequency rows whose residue vectors have a uniform squared norm bound.

The proof begins by locating two distinct prime weights that can be used together at a common design order. Their coprimality lets us represent a prime filler by a nonnegative combination of the two weights within the available master slots. A positive prime convolution then certifies existence of $k$ MOLS. The main obstacle is that the tests for the two designs can remove products in an uneven way across residue classes. We first control the deleted prime weight in each reduced class, and compare the surviving arithmetic model with a uniformly positive ideal model. The fourth moment controls the targets where this comparison fails. A separate weighted estimate for the prime filler controls the targets where the model is large but the actual convolution vanishes. The two estimates count distinct exceptional orders on a single tile, and a closed-interval cover gives the theorem.

\section{Scales and the prime estimates}\label{scale}
For the rest of the proof fix $a,B$ as in Theorem~\ref{main}, and let
\begin{gather}
 k=\lfloor X^{1/4}/L^a\rfloor,\quad r=k+2,\quad h=2^m\text{ least with }h\ge r,\quad g=2h-1,\notag\\
 T=\sqrt X/h,\quad j=T/h,\quad H=T/1024,\quad Z=T^2,\quad D_*=X/T,\notag\\
 W=\lceil L^{6+2B}\rceil,\qquad R=\lfloor W^{1/4}\rfloor.\label{params}
\end{gather}
The order variables, prime variables, moduli and counts are integers. The scales $X,U,Y,T,j,H,Z,D_*$ are real, while $W$ and $R$ are positive integers. We use $\ll$ for an absolute bound, with subscripts when dependence matters. As $X\to\infty$ we have
\[
 j\asymp L^{2a},\quad X=TD_*,\quad Z^2=Xj^2,\quad j/L^2\to\infty,
 \qquad h^2/T\to\infty,
\]
while $T,h,D_*$ grow by positive powers of $X$ up to powers of $L$. In particular $W<T$, $R<T$, $R^4\le W$, and $W=o(Z)$, eventually uniformly in $U\in[X,2X]$. We shall first treat $[U,U+W]$ for such a real $U$ and arbitrary subsets of its distinct even integer targets, even if its right endpoint lies beyond $2X$.

Write $\lambda(n)=\log n$ for positive primes and $0$ for other integers, including nonpositive integers. Write $\theta(x;q,c)$ and $\psi(x;q,c)$ for the prime-only and von Mangoldt sums up to $x$ in the residue class $c\bmod q$. The following form of the GRH mean square will be used. If $P\ge2$, $q$ is a positive integer with $q\le P$, $1\le s\le P$, and $\mathcal L=\log(2qP)$ (distinct from the global $L$), then
\begin{equation}\label{tiers}
 \begin{aligned}
 \sum_{c(q)}^*\int_P^{2P}\abs{\psi(x+s;q,c)-\psi(x;q,c)-s/\ph(q)}^2dx
 &\ll Ps\mathcal L^4\quad(1\le s\le P),\\
 &\ll Ps\mathcal L^2\quad(s\ge\mathcal L^2).
 \end{aligned}
\end{equation}
The same long-increment bound holds for $\theta$; throughout the fixed positive slabs used below the prime-only prefix estimate is
\begin{equation}\label{prefix}
 \sum_{c(q)}^*\int_{I}\abs{\theta(x+s;q,c)-\theta(x;q,c)-s/\ph(q)}^2dx\ll P(sL^2+L^4).
\end{equation}
Here $I$ is contained in fixed positive multiples of $P$, $\log(2qP)\ll L$, and the padded increments must still fit the dyadic ranges. The latter requirement holds for each use: parent and weight increments are at scale $T$, the quotient prefixes have length $O(T)$ at scale $D_*$, and the filler prefixes have length $O(W)$ at scale $Z$. In deriving \eqref{prefix}, pad a short increment $s$ by $J\asymp L^2$ and write its centered error as the difference of the errors of lengths $s+J$ and $J$, with the second start translated by $s$. Apply the long estimate to both, using a bounded number of dyadic slabs. This also covers real $0\le s<1$ without replacing the centered weight by an integer approximation.

The classical GRH mean-square estimate of Prachar \cite{P}, extending the short-interval method of Selberg \cite{Selberg}, is stated in Goldston--Y\i ld\i r\i m \cite[(1.1), (1.3)--(1.4)]{GY} in precisely this range and with the stronger bound $Ps\mathcal L^2$. Here we summarize the fixed-height proof of the two tiers used in the Lean development. For a primitive character $\chi$ of conductor $q_0\le q\le P$, put $\psi_\chi(u)=\sum_{n\le u}\chi(n)\Lambda(n)$ and $\delta_\chi=1$ in the conductor-one principal case and $0$ otherwise. For $P\le u\le3P$ the fixed-height form used here is
\[
 \psi_\chi(u)-\delta_\chi u
 =-\sum_{\substack{0<\Re\rho<1\\|\Im\rho|<P}}\frac{u^\rho}{\rho}+O(\mathcal L^2),
\]
where the zeros of $L(s,\chi)$ are counted with multiplicity. The pointwise bound follows under GRH from the truncated explicit formula and unit-window zero count, which is $O(\mathcal L)$ at heights at most $P$. We take the formal versions of these unconditional classical ingredients from the Alp\"oge--Claude release \cite{Alpoge}. The original result was checked with Lean 4.33.1 and Mathlib tag \texttt{v4.33.1}, commit \texttt{0df444a3} \cite{Sutherland}. We adapted the selected analytic proofs to our pinned Lean 4.35.0 environment, including compatibility and tactic repairs, and rebuilt those adapted proofs. Their local verification is separate from the published checks of the original full proof. Dirichlet GRH remains an explicit hypothesis here. For classical background see Davenport \cite[Chs. 15--19]{Davenport} and Montgomery--Vaughan \cite[Ch. 12]{MVT}. The exact same finite zero set is used at both real endpoints. The corresponding formal statements are \texttt{alpoge\_fixed\_endpoint} and \texttt{alpoge\_fixed\_increment\_error} in \mbox{\texttt{PracharPrimitiveEndpoint.lean}}. Split at height $P/s$. For the low zeros express the difference by an integral of $(x+u)^{\rho-1}$; for the high zeros estimate the two endpoint sums with coefficients $1/\rho$. On a fixed positive multiplicative slab, the Fourier integral in $\log x$ is bounded by a triangular majorant with a quadratically decaying difference-frequency kernel. The local zero count bounds its Schur row sums by $O(\mathcal L)$. The number of low zeros and the sum of $|\rho|^{-2}$ over high zeros are respectively $O((1+P/s)\mathcal L)$ and $O((s/P)\mathcal L)$, by summing unit windows. Thus the integrated primitive-character bound is $O(Ps\mathcal L^2+P\mathcal L^4)$. In Lean these contributions are assembled into the two separate variance tiers displayed in \eqref{tiers}; the combined expression here is a convenient intermediate bound.

If a character modulo $q$ is induced from a primitive character, the discrepancy is supported on prime powers of primes dividing $q$, and has absolute value at most $\omega(q)\log(3P)=O(\mathcal L^2)$ at each increment. Write $E_\chi=\psi_\chi(x+s)-\psi_\chi(x)-\delta_\chi s$, with $\delta_\chi$ now indicating the principal character modulo $q$. Finite character Parseval gives
\[
 \sum_{c(q)}^*\left|\psi(x+s;q,c)-\psi(x;q,c)-s/\ph(q)\right|^2
 =\frac{1}{\ph(q)}\sum_{\chi\bmod q}|E_\chi|^2 .
\]
Averaging the uniform character estimates yields \eqref{tiers}, including $q=1$. To remove prime powers, let $P_2(x,s)=\sum_{x<p^\nu\le x+s,\,\nu\ge2}\log p$. Each prime power is charged for at most $s$ units of starting-point measure, and the elementary total power mass up to $3P$ is $O(\sqrt P)$. Thus $\int_P^{2P}P_2(x,s)\,dx\ll s\sqrt P$. For each exponent $\nu\ge2$ the possible bases occupy an interval of length $O(1+s/\sqrt P)$ in the relevant slab. Summing over the $O(\log P)$ possible exponents yields $\sup P_2\ll(1+s/\sqrt P)\log^2(2P)$. Hence $\int_P^{2P}P_2^2\,dx\ll Ps\mathcal L^2$ for $s\le P$. The sum of squared class masses is at most the squared total mass, since the masses are nonnegative. This proves the asserted long prime-only bound. The fixed-height formula, local zero count, integrability, induced-character transfer and residue tiers are all included in the formal development, which closes the analytic-source proofs from the adapted Alp\"oge development \cite{Alpoge}.

We also use the interval upper sieve $\pi(x+b;q,c)-\pi(x;q,c)\ll b/(\ph(q)\log(b/q))$ for $x\ge0$, positive integer $q$, $(c,q)=1$ and $b/q$ tending to infinity, uniformly in the starting point, and the discrete additive large sieve in the form
\begin{equation}\label{ls}
 \sum_{n=s}^{s+N-1}\abs{\sum_i u_i e(n\alpha_i)}^2
 \ll(N+1/\sigma)\sum_i\abs{u_i}^2,
\end{equation}
where $e(x)=\exp(2\pi i x)$ and the distinct frequencies have circular spacing at least $\sigma$. These are classical sieve estimates \cite{MV}; the required restricted upper-sieve and spacing versions are proved in the formal development.

\section{Surviving prime representations and the design construction}\label{design}
For each prime $T<t\le3T/2$, use the tent of width parameter $b_t=Z/(131072t)$, supported on $[U/t-29b_t,U/t-27b_t]$, increasing linearly from zero to one on the first half and decreasing linearly to zero on the second. Denote its value at $d$ by $b(t,d)$. Its integral equals $b_t$. Define nonnegative finite weights
\[
 A_0(m)=\sum_{td=m}\lambda(t)\lambda(d)b(t,d),\qquad
 M_0=\sum_{T<t\le3T/2}\lambda(t)b_t .
\]
Sums in $t$ are over the master primes in the displayed band. All $d$ in the actual support are primes near $U/t\asymp D_*$. The long prime estimate at scale $T$, averaged over starts in $[T,5T/4]$ at increment $T/4$, gives a start with prime weight $T/4+O(\sqrt T L)$. This interval lies within the master band. The prime upper sieve supplies the upper master mass $O(T)$. Hence $M_0\asymp Z$. Applying the same sieve on each strip of length $O(T)$ bounds $\sum_m A_0(m)\ll Z$.

A width-$r$ transversal design consists of words on $r$ coordinates such that every pair of coordinates covers all symbol pairs exactly once. In an incomplete design $\inc(r,A;w)$ there are $A$ ordinary symbols and a common hole of size $w$, so the total alphabet has size $A+w$. Pairs with both symbols in the hole are omitted. With several disjoint holes, only pairs internal to one hole are omitted; ordered cross-hole pairs are covered. A complete width-$r$ design of order $N$ yields $r-2$ MOLS.

\noindent\textbf{Parent construction (Korsky).} For $h$ a power of two and $2\le r\le h$, the construction of \cite[Lemmas 2.1--2.2]{K}, with Korsky's $a=hg$ and $j=w$, gives
\begin{equation}\label{parent}
 \inc(r,hgp+hs;hw),\qquad p\text{ prime},\quad 2r+1<p,\quad 2s+1,2w+1\le p.
\end{equation}
Here are the local ingredients, each with ordinary size $hg$. In $\F_{2h}$ choose a nonzero $\F_2$-linear functional $\tau$ and set
\[
 S_\epsilon=\{(x,y)\in\F_{2h}^2:\tau(xy)=\epsilon\},\qquad \epsilon\in\{0,1\}.
\]
For $x\ne0$ each level contains $h$ values of $y$; for $x=0$ all $2h$ lie in $S_0$. Hence $|S_1|=hg$ and $|S_0|=hg+2h$. On an affine line parametrized by $(x,y)=(x_0+au,y_0+bu)$ the constraint $\tau(xy)=\epsilon$ is affine $\F_2$-linear in $u$, since squaring in characteristic two is linear over $\F_2$. Each nonempty line section therefore has size $h$ or $2h$. Use width-$r$ field designs on the sections, with the constant words removed. Every ordered unequal pair is covered on its unique line. For the zero-hole seed use $S_1$ and restore all constant words. For the two-hole seed use $S_0$, omit the ingredients on two distinct nonzero vertical lines (their sections have size $h$), and restore constant words only outside those sections. The omissions are exactly the within-hole pairs. The one-hole seed uses the product of the field designs of orders $2h$ and $h$, omitting the words above a chosen constant word of the first factor. These constructions work at $r=h$ because the field designs only require $r$ distinct finite abscissas.

For the master use $r$ distinct nonzero nonsquares $x_i$ in $\F_p$ as primary abscissas. Choose $s$ distinct nonzero squares $y_j$ as extra abscissas, with mark $(y_j,y_j^2)$ at each. At the extra abscissa zero choose $w$ distinct nonzero ordinates outside $-(\F_p^\times)^2$. Each choice set of nonzero squares or nonsquares has $(p-1)/2$ elements, as does the set of permitted nonzero ordinates at zero. The hypotheses of \eqref{parent} guarantee these choices.

The master words are the affine graphs $z=ux+v$, with $u,v\in\F_p$. Each graph meets at most two parabola marks because $x^2=ux+v$ is quadratic; if it meets two, at $y_i,y_j$, then $v=-y_i y_j\in-(\F_p^\times)^2$. It therefore meets no mark at zero. Each graph meets at most one of the marks at zero. In total it meets zero, one or two marks. On that graph insert respectively the zero-, one- or two-hole seed just constructed, with $hg$ ordinary symbols and one hole of size $h$ for each mark it meets.

At primary coordinate $i$, label an ordinary slot of a seed word by the pair of its master ordinate $ux_i+v$ and its local ordinary symbol. Label each of its hole slots by the marked point and an index in a fixed $h$-element set, using the same hole labels at all primary coordinates. Each primary alphabet now has $hgp$ ordinary symbols and one $h$-element slot set per marked point. Treat all the slot sets at abscissa zero together as one common hole of size $hw$, and each parabola mark as a separate hole of size $h$.

In any ordered projection onto distinct primary coordinates, two ordinary symbols fix two distinct abscissas and two ordinates, hence a unique affine graph. For an ordinary symbol paired with a marked slot the ordinary abscissa and the mark's abscissa are distinct; for slots of two distinct holes the abscissas are likewise distinct. These pairs fix a unique graph and are covered exactly once by the local seed on it, in either directed order. Pairs internal to one marked slot set are omitted by that seed. Distinct marks at zero cannot occur on the same graph, so their cross pairs are omitted as well, precisely as required for the combined hole. Finally fill each of the $s$ separate size-$h$ holes by a width-$r$ field design of order $h$. Only the combined zero-abscissa hole remains. The ordinary size is $hgp+hs$, proving \eqref{parent}, including $s=0$ or $w=0$. This is the weighted composition of Brouwer and van Rees \cite[Theorem 1.1]{BVR}, with the local seeds justified at $r=h$ as well.

Choose a common endpoint $x\in[H,3H/2]$ such that all but $O(hL^2/j)$ reduced classes mod $h$ have two distinct prime witnesses in $(x,x+H/2]$. To see this, average the squared prime-only class errors at increment $H/2$. The integral is $O(H^2L^2)$ on these starts, so dividing by their length $H/2$ gives a common endpoint with summed squared error $O(HL^2)$. Each class with at most one prime has squared error $\gg(H/h)^2$, since the expected weight is $H/h\gg L$. This proves the count and fixes one pair of prime witnesses $w_1,w_2$ in each surviving class. Delete $d$ if its negative class is deficient. All witnesses are greater than $h$ eventually.

For a surviving odd class $d\bmod h$, the two parent integers $A_i=d-(h-1)w_i$ are divisible by $h$. For $A_i=hv_i$ we require a prime $p$ in
\[
 (v_i/(g+1/4),v_i/g].
\]
Indeed then $v_i=gp+s$ with $0\le s<p/4$, $p\asymp T$, and $w_i\le2H$ meets \eqref{parent}. The tent support lies inside $[U/t-T/4096,U/t]$, and both tests contain the interval
\[
 (C(t)-j/64,C(t)-j/128],\qquad C(t)=U/(thg).
\]
For the inclusion, the displacement of $v_i/g$ from $C(t)$ is at most $T/(4096hg)+2H/g\le j/256$, whereas the prime test has length greater than $j/40$. Delete every master $t$ for which this common interval contains no prime. Thus two parent tests pass throughout every surviving strip, with the same common endpoint $x$.

Using \eqref{parent} at $A_i$ gives an $hw_i$ hole at order $A_i+hw_i=d+w_i$. Inserting the product of width-$r$ field designs of orders $h,w_i$ into this hole, with the words above the zero word of the first factor omitted, leaves a $w_i$ hole. Therefore at ordinary size $d$ both weights $w_1,w_2$ are available. The zero weight is supplied by the field design of prime order $d$. For the target $n\in[U,U+W]$, a product of positive weight satisfies $tH/8<n-td\le tH/4$ for all sufficiently large $X$. This follows from the exact support $27Z/131072\le U-td\le29Z/131072$, the band $T<t\le3T/2$ and $W=o(Z)$ with the displayed constants.

Let $f=n-td$ be prime. Since $f>4H^2$ and $w_i\in(H,2H]$, choose $0\le b<w_1$ with $bw_2\equiv f\pmod{w_1}$. Then $a'=(f-bw_2)/w_1\ge0$ and $a'+b<f/H\le t/4$. Put $a',b$ weights $w_1,w_2$ and zero weights in one extra coordinate of a field design of order $t$. The weighted master construction of Wilson \cite{Wilson}, in its incomplete-design form \cite{BVR}, yields one hole of size $f$, which is filled by the field design of order $f>r$. If $A$ denotes the subweight of $A_0$ remaining after the two deletions, we have proved
\begin{equation}\label{designimp}
 (A*\lambda)(n)>0\quad\Longrightarrow\quad N(n)\ge k.
\end{equation}
The use of the same prime base $d$ for the two weights is essential to the construction.

\section{The residue cap for deleted products}\label{delete}
Set $\delta=L^2/j$, and $D=A_0-A$. We first bound the prime weight of failed masters. Put $\ell=j/512$. The map $C(t)$ is decreasing on the master band with derivative bounded above and below in absolute value. Select one representative of each occupied cell of width $\ell$ containing a failed center. An actual failed interval has length $4\ell$; a subinterval of possible starts of length $\ell$ gives a deficit $\ell$ in the prime increment of length $\ell$. At most two such start intervals overlap, by the cell separation. If $K_c$ cells are occupied, the prime-only variance at scale $T$ gives $K_c\ell^3\ll T\ell L^2$. On the master band $2/9\le |C'(t)|\le2$, so each inverse cell is an interval $[a_i,b_i]$ of length at most $9\ell/2$. Almost every start in $[a_i-\ell,a_i]$ with increment $6\ell$ covers that interval. The dilated start intervals have bounded overlap by the derivative bounds. If $E_1(y,s)$ denotes the prime-only centered error at modulus one, averaging the weight and using Cauchy--Schwarz gives
\[
 \sum_{t\,\text{failed}}\lambda(t)
 \ll K_c\ell+\frac1\ell\sqrt{K_c\ell}\sqrt{T\ell L^2}
 \ll K_c\ell+L\sqrt{K_cT}=O(T\delta).
\]
This estimate charges actual failed prime masters even though the cells were chosen after the tests.

We require a uniform residue cap, not merely a bound for the total deleted mass.
\begin{lemma}\label{rescap}
For all sufficiently large $X$ depending only on $a,B$, the common endpoint $x$ in Section~\ref{design} can be chosen so that, simultaneously for all squarefree $q\le R$ and $(c,q)=1$,
\[
 \sum_{m\equiv c\bmod q}D(m)\ll_{a,B} Z\delta/\ph(q).
\]
Nonunit classes have zero mass.
\end{lemma}
The direct Lean version has an existential common endpoint and explicit scale hypotheses, and covers the larger range $q\le T^{1/1000}$ under those hypotheses.
\begin{proof}
For failed master primes, fix $t$ and use the interval upper sieve in the class $d\equiv ct^{-1}\pmod q$ on the strip of length $O(T)$. At height $d\asymp D_*$ the Brun--Titchmarsh upper count on an interval of length comparable to $T$ is $O(T/(\ph(q)\log(T/q)))$. Since $q\le R$ is polylogarithmic, $\log D_*/\log(T/q)=O(1)$, so its prime weight is $O(T/\ph(q))$. Combining with the failed-master bound gives the claim for that deletion.

For missing classes we prove, uniformly in odd $c_0\pmod h$ and unit $c\pmod q$,
\begin{equation}\label{twod}
 \sum_{\substack{T<t\le3T/2,\ |d-U/t|\le T\\d\equiv c_0\ (h),\ td\equiv c\ (q)}}\lambda(t)\lambda(d)
 \ll Z/(h\ph(q)).
\end{equation}
If $q$ is even, reduce it to its odd part as both prime variables are odd and $q$ is squarefree. Split $t$ into its $\ph(q)$ unit classes $b\pmod q$; then $d\equiv cb^{-1}\pmod q$. For $z=\lfloor T^{1/1000}\rfloor$, let $\mathcal F$ be the odd squarefree integers at most $z$ coprime to $q$. With
\[
 G=\sum_{a\in\mathcal F}\frac1{\ph(a)},\quad y_a=\frac{\mu(a)}{G\ph(a)},\quad
 \xi_a=a\sum_{\substack{r\in\mathcal F\\a\mid r}}\mu(r/a)y_r,
\]
M\"obius inversion gives $\xi_1=1$, $|\xi_a|\le a$ and $\sum_{a,b\in\mathcal F}\xi_a\xi_b/[a,b]=1/G$. The product of squared divisor weights majorizes the indicator of two primes exceeding $z$. The identity for the last sum follows by writing $(a,b)=\sum_{r\mid(a,b)}\ph(r)$. These are the usual normalized Selberg divisor weights: for $a\in\mathcal F$, $|\xi_a|=\frac{a}{G\ph(a)}\sum_{m\in\mathcal F,\ m\le z/a,\ (m,a)=1}1/\ph(m)\le1$, since including all $em$ with $e\mid a$ in $G$ multiplies the last sum by $a/\ph(a)$. We use only the weaker bound $|\xi_a|\le a$.

Enlarge the strip in \eqref{twod} to the half-open strip $(U/t-2T,U/t+2T]$. For lcm indices $e_1,e_2\le z^2$, CRT leaves one class of $t$ modulo $qe_1$ and one of $d$ modulo $hqe_2$. There is no required coprimality between $e_1$ and $e_2$. The lattice count is
\begin{equation}\label{lattice}
 \frac{2T^2}{h q^2 e_1e_2}+O_{a,B}(T^{0.98}).
\end{equation}
Here is the uniform floor error argument. Subtract the floors of $(U/(t_0+qe_1u)\pm2T-d_0)/(hqe_2)$ over $N\asymp T/(qe_1)$ consecutive integers $u$. For each Fourier index $1\le l\le T^{1/20}$ the third derivative of the multiplied phase has constant sign and magnitude comparable to $\eta=l q^2 e_1^3/(e_2Tj)$. For large $X$ this lies between $T^{-1.03}$ and $T^{-0.91}$, with $N\ge T^{0.98}$. The denominator stays comparable to $T$ and away from zero also on the interval enlarged by the differencing length $K\ll N$ below, so these derivative bounds hold throughout it. To see the resulting cancellation, difference the phase by integers $1\le v\le K=\lfloor\eta^{-1/3}\rfloor$. The second derivative of the differenced phase has magnitude comparable to $v\eta$, since the original third derivative has constant sign. The second-derivative exponential-sum estimate and the differencing inequality give
\[
 |S_l|^2\ll \frac{N^2}{K}+\frac{N}{K}\sum_{v\le K}\left(N\sqrt{v\eta}+\frac1{\sqrt{v\eta}}\right)
 \ll N^2\eta^{1/3}+N\eta^{-1/3}.
\]
In our range $K<N$ and $N\le T$, so $|S_l|\ll T^{0.86}$ uniformly in $l$ and the congruence classes.

For the real floor errors, let $Q=\lfloor T^{1/20}\rfloor$ and $\delta_0=T^{-1/40}$. The Fej\'er kernel $Q^{-1}|\sum_{v=0}^{Q-1}e(vx)|^2$ has integral one, nonnegative values and tail integral $O(1/(Q\delta_0))$ outside circular distance $\delta_0$ of zero. The tail bound follows by the geometric-series formula and the bound $|\sin(\pi x)|\gg\norm{x}_{\mathbb R/\mathbb Z}$. Convolve an arc enlarged by $\delta_0$ at both ends with this kernel, then add the tail bound to majorize its indicator. A trimmed arc and subtraction of the tail bound give a minorant, also at endpoints. Their constant Fourier coefficients differ from the arc length by $O(\delta_0+1/(Q\delta_0))$, and all nonconstant Fourier coefficients have absolute value at most one. Thus the discrepancy of the phase residues in every arc is
\[
 O\left(N\left(\delta_0+\frac{1}{Q\delta_0}\right)+Q T^{0.86}\right)=O(T^{0.98}).
\]
Integrating these arc-count bounds over the fractional-part threshold gives the same error for each sum of fractional parts relative to $N/2$. This covers the half-open floor convention even when a phase lies exactly at an integer. The continuous lengths contribute the main term of \eqref{lattice}. The endpoint remainder of at most one progression step costs $O(T/(hqe_2))=O(j)$, absorbed into its error.

The four coefficient sums cost $O(z^8)$ using $|\xi_a|\le a$. The resulting error $O(qT^{0.988})$ is negligible compared with $Z/(h\ph(q)L^2)$ since $q,j,L$ are polylogarithmic and $Z/h=Tj$. The main term after summing $\ph(q)$ classes and using the two quadratic forms is $2Z\ph(q)/(h q^2G^2)$. Partition positive integers at most $z$ coprime to $2q$ into complete blocks of length $2q$. Their harmonic weight is $\gg(\ph(q)/q)\log z$. Decomposing each into a squarefree number times a square shows this weight is at most $\zeta(2)G$. Thus $G\gg(\ph(q)/q)L$. Multiplication by the maximum product of prime logarithms, $O(L^2)$, proves \eqref{twod}. Summing over the $O(h\delta)$ deficient classes at the fixed endpoint $x$ supplies the other deleted mass cost. Nonunit residues have zero mass because both actual prime factors exceed $R$.
\end{proof}

\section{From the residue cap to a small pointwise error}\label{model}
Let $c_q(u)=\sum_{b(q)}^*e(bu/q)$ be the Ramanujan sum, and use
\[
 V_R(u)=\sum_{q\le R}\frac{\mu(q)}{\ph(q)}c_q(u).
\]
If $D$ is as in Lemma~\ref{rescap}, the divisor formula for $c_q$ and the uniform cap at every divisor $d\mid q$ give
\begin{align}
 \abs{(D*V_R)(n)}
 &\ll Z\delta\sum_{q\le R,\ q\text{ squarefree}}
 \frac1{\ph(q)}\sum_{d\mid q}\frac{d}{\ph(d)}\notag\\
 &\ll Z\delta(1+\log R)^2.\label{delpoint}
\end{align}
To justify the final bound, write $q=dv$ so $(d,v)=1$. The nonnegative rectangle sum is bounded by the product of $\sum_{d\le R}d/\ph(d)^2$ and $\sum_{v\le R}1/\ph(v)$, both $O(1+\log R)$. For example, $d/\ph(d)=\sum_{e\mid d}\mu(e)^2/\ph(e)$, and the analogous expansion of $(d/\ph(d))^2$ follows by multiplying its prime factors. Summing the resulting harmonic series costs $1+\log R$ times an absolutely convergent divisor sum. This proves a uniform bound for all integer targets on the tile; the terms outside the unit classes vanish by the cap.

For the undeleted model, put
\[
 B_q(c)=\sum_{m\equiv c\bmod q} A_0(m)-M_0/\ph(q)\qquad ((c,q)=1).
\]
We claim that uniformly in $q\le R$,
\begin{equation}\label{row}
 \sum_{c(q)}^*|B_q(c)|^2\ll XL^3.
\end{equation}
Indeed for each master $t$, let $y'$ be before the support of the tent and put $E(y',u-y';q,c)=\theta(u;q,c)-\theta(y';q,c)-(u-y')/\ph(q)$. Integration by parts against the two constant slopes gives
\[
 \sum_{d\equiv c\bmod q}\lambda(d)b(t,d)-\ph(q)^{-1}\int b(t,u)\,du
 =-\int b'_u(t,u)\,E(y',u-y';q,c)\,du.
\]
The integral is over the tent support and the slopes have size $O(1/T)$. The identity holds for every such start, including at integer endpoints, since the tent is continuous and vanishes at both ends. Average it over starts in an interval of length comparable to $T$ before the tent. Cauchy--Schwarz in the prefix and start variables yields $T^{-2}$ times the double integral of the squared class error, over prefixes of length $O(T)$ and the selected start interval. The chosen starts for distinct integer masters are disjoint since their centers $U/t$ are separated by at least $4h^2/9$ and $h^2/T\to\infty$. Applying \eqref{prefix} at scale $D_*$ gives a summed row error $O(D_*L^2)$. Multiplication by $t$ permutes the classes because every master exceeds $q$. Finally Cauchy--Schwarz over the master primes costs $\sum_t(\log t)^2\ll TL$, giving \eqref{row} since $TD_*=X$. The use of the tent's actual integral normalizes the main term to $M_0$.

The ideal model is
\[
 I_R(n)=M_0\sum_{q\le R}\frac{\mu(q)^2}{\ph(q)^2}c_q(n).
\]
Adapting Korsky's odd-denominator truncated-series positivity \cite[Lemma 5.1]{K} supplies a fixed positive lower bound for $I_R(n)/M_0$ on even $n$. For the odd squarefree denominators, group by $(q,n)$. The first contribution in each group is positive and the sum of the absolute subsequent contributions relative to it is at most $\prod_{p>2}(1+(p-1)^{-2})-1<1$. In fact the sum of $(p-1)^{-2}$ over odd primes is at most $\tfrac14\sum_{m\ge1}m^{-2}\le7/16$, by bounding the tail from $m=3$ by $\int_2^\infty x^{-2}\,dx$. Hence the product is at most $\exp(7/16)\le16/9$, using $\exp(x)\le(1-x)^{-1}$ for $0\le x<1$. The group with $(q,n)=1$ alone contributes at least $2/9$ and the other groups are nonnegative. The even denominators $q=2v$ give another nonnegative odd-denominator sum with cutoff $R/2$ since $c_2(n)=1$. Thus $I_R(n)\ge2M_0/9$ for every $R\ge1$ and even $n$, also the constant used in the formal proof. Since $j\asymp L^{2a}$ and $a>1$, \eqref{delpoint} is $o(Z)$. At any even target where the surviving model is at most a sufficiently small fixed multiple of $Z$, the undeleted error
\begin{equation}\label{errF}
 F(n)=(A_0*V_R)(n)-I_R(n)
 =\sum_{q\le R}\frac{\mu(q)}{\ph(q)}
  \sum_{b(q)}^*\sum_{c(q)}^*B_q(c)e(b(n-c)/q)
\end{equation}
has absolute value $\gg M_0\gg Z$. The finite expansion uses the fact that all model offsets $n-m$ on the tile are positive.

\section{A fourth moment for rational-frequency rows}\label{fourth}
\begin{lemma}\label{crt}
Let $R\ge2$ be integral and let $B_q$ be arbitrary complex vectors on the units modulo each squarefree $q\le R$. Suppose $\sum_{c(q)}^*|B_q(c)|^2\le E$. Define $F$ by the right side of \eqref{errF}. For every interval of $N$ consecutive integers,
\[
 \sum_n |F(n)|^4\ll (N+R^4) E^2(1+\log R)^{500}.
\]
\end{lemma}
\begin{proof}
Write $F=\sum_q F_q$ where $F_q$ is its row. Orthogonality of the complete residue system, with counting measure, gives
\begin{equation}\label{rownorm}
 \sum_{n\bmod q}|F_q(n)|^2\le(q/\ph(q))^2 E.
\end{equation}
Let $\mathcal P$ be the product of the primes up to $R$. Expanding $F F\overline F\overline F$ in the average over $\Z/\mathcal P\Z$, consider an ordered tuple $(q_1,q_2,q_3,q_4)$ of squarefree denominators and let $d=[q_1,q_2,q_3,q_4]$. If a prime dividing $d$ occurs in exactly one denominator, averaging first over the corresponding CRT coordinate gives zero. Every Fourier numerator of the row is a unit and so its character in that prime coordinate is nontrivial. Conjugation preserves the vanishing.

For a remaining tuple, each prime coordinate occurs in at least two rows. For nonnegative functions $g_i$ of their respective prime coordinates, summing the product over the complete residue period $d$ costs at most the product of their counting-measure $\ell^2$ norms. This uses a discrete coordinatewise H\"older argument of the kind studied by Finner \cite{Finner}. To prove the assertion directly, fix all coordinates except one occurring in $k\ge2$ factors, apply H\"older with $k$ equal exponents and use $\norm{v}_k\le\norm{v}_2$. Replace each involved factor by its $\ell^2$ norm over that coordinate. Iterate; the nested norms equal the full counting-measure norms, including constants and empty supports. Consequently \eqref{rownorm} bounds the absolute normalized tuple average by $E^2d^{-1}\prod_i q_i/\ph(q_i)$.

Every prime of $d$ belongs to one of $6+4+1=11$ subsets of the four rows of size at least two. For $p\ge2$ the contribution of $\prod_i q_i/\ph(q_i)$ at that prime is at most $(1-1/p)^{-4}\le16$. Summing the tuple bounds over all these incidence configurations gives
\begin{equation}\label{euler}
 \frac{1}{\mathcal P}\sum_{n\bmod \mathcal P}|F(n)|^4\le E^2\prod_{p\le R}(1+176/p)
 \ll E^2(1+\log R)^{500}.
\end{equation}
For the last elementary inequality put $s=1+1/\log R$. Then $1/p\le e\,p^{-s}$ for $p\le R$, and $\sum_p p^{-s}\le\log\zeta(s)\le\log(1+\log R)$ by the Euler product and integral comparison. Any fixed exponent larger than $176e$ suffices for this written Euler-product argument. In the checked alternative complete-period estimate the product is bounded more sharply by $\exp(11\sum_{p\le R}p^{-1}+122\sum_{p\le R}p^{-2})$. The checked proof of the polylogarithmic bound passes through the majorant $e^{177}(3+6/\log 2)^{44}(1+\log R)^{44}$ before weakening to exponent 500 in the stated general inequality. The strict asymptotic exponent range in Theorem~\ref{main} is independent of this weakening. The argument includes $q=1$, whose row has a single constant coordinate.

Now expand $F(n)^2$ and group coefficients at identical pair frequencies modulo one. Each resulting frequency has reduced denominator at most $R^2$ and denominator dividing $\mathcal P$. Distinct frequencies have circular spacing at least $R^{-4}$. Complete-period Parseval identifies the sum of the squared absolute grouped coefficients with the left side of \eqref{euler}. Apply \eqref{ls} to this grouped expansion on the stated interval. This proves the lemma. The proof allows all coincidences of pair frequencies and makes no independence assumption on the vectors at different moduli. The general-vector statement is checked separately in Lean. The principal proof uses its arithmetic-model specialization, and the independently checked general residue cap in Lemma~\ref{rescap} likewise has an in-chain specialization.
\end{proof}

Use Lemma~\ref{crt} with $E\ll XL^3$ from \eqref{row} and the block starting at $\lceil U\rceil$ of length $W+1$. It contains every integer in $[U,U+W]$. The number of distinct even targets on which the surviving model is below its fixed positive threshold is therefore
\begin{equation}\label{low}
 \ll_{a,B}\frac{W X^2 L^6(1+\log R)^{500}}{Z^4}
 = O_{a,B}\left( W\frac{L^6(1+\log R)^{500}}{j^4}\right)
 = O_{a,B}(W/L^B).
\end{equation}
The last step uses $j\asymp L^{2a}$, $\log R=O_B(\log L)$ and the strict inequality $8a>6+B$. This is the second logarithmic constraint in the main theorem. A full-period fourth moment alone would not suffice without the grouped-frequency spacing that gives the factor $W+R^4$.

\section{The filler estimate on one tile}\label{filler}
It remains to count the exceptional even targets whose surviving model is large. The argument below retains the actual surviving product weights, so it is independent of the choice of deletion. Put $\Delta(f)=\lambda(f)-V_R(f)$. For shift starts $y$ in $I=[U-Z/1000,U-Z/10000]$, choose a fixed smooth cutoff of the actual filler differences and write
\[
  J_y=(y,y+W]\cap\Z,\qquad \Delta_y(f)=\Phi((f-U+y)/W)\Delta(f),\qquad
  \avg{G}=Z^{-1}\int_I G(y)\,dy.
\]
Choose a fixed smooth base cutoff $\phi$ vanishing for $u\le0$ or $u\ge3$ and equal to one on $[3/4,9/4]$, and put $\Phi(z)=\phi(\tfrac34(z+2))$. This is the formal shifted convention, with start $U-2W-y$ and scale $4W/3$. It gives $\Phi=1$ on $[-1,1]$ and zero for $|z|\ge2$. All necessary filler offsets from the tent are of scale $Z$ and inside the shift slab up to the fixed support enlargement. For every real frequency $\alpha$,
\begin{equation}\label{fillerspec}
 \avg{\abs{\sum_f\Delta_y(f)e(\alpha f)}^2}\ll W^{3/2}L^2,
 \qquad \sum_{Z/20000\le f\le Z/500}\abs{\Delta(f)}^2\ll ZL.
\end{equation}
We use the rational approximation and Ramanujan cutoff of Korsky \cite[Lemma 4.1]{K} in the normalized shift mean square. Choose a reduced $b/q$ with $q\le\sqrt W$ and $|\beta|=|\alpha-b/q|\ll1/(q\sqrt W)$ on the circle. All filler primes in the enlarged band exceed $q$, since $q\le\sqrt W=o(Z)$. The residue prefix estimate \eqref{prefix}, followed by Cauchy--Schwarz over the reduced classes, bounds the normalized squared error of the rational twist of a prefix of length $s$ by $O(q(sL^2+L^4))$. Subdivide the window into $N_1\asymp1+W|\beta|$ pieces of length $V\asymp W/N_1$; then $qN_1\ll\sqrt W$ and $V\gg\sqrt W\gg L^2$. Each piece has left endpoint $U-y$ plus a fixed offset. For every prefix $0\le s\le V$, translation therefore gives the same normalized shift $L^2$ bound uniformly in the piece and $s$. Abel summation followed by Minkowski's integral inequality bounds the norm on a piece by the uniform prefix norm times the endpoint weight and the total variation of the weight, $O(1+V|\beta|)=O(1)$. Summing the norms over all pieces gives squared norm $O(qWN_1L^2)=O(W^{3/2}L^2)$.

The rational main term is $\kappa_q\int_{\mathbb R} w_y(u)\,du$, where $\kappa_q=\mu(q)/\ph(q)$ by the complete reduced-class sum and $w_y(u)=\Phi((u-U+y)/W)e(\beta u)$. For $q\le R$ the unique opposite reduced mode of $V_R$ contributes $\kappa_q\sum_{f\in\Z}w_y(f)$ (both coefficients vanish when $\mu(q)=0$). On each unit interval $[f,f+1]$, integrate the difference between its sampled value and $w_y(u)$, using the fundamental theorem of calculus. Summing gives
\[
 \left|\sum_f w_y(f)-\int_{\mathbb R}w_y(u)\,du\right|
 \le\int_{\mathbb R}|w_y'(u)|\,du\ll 1+W|\beta|.
\]
Here $|\kappa_q|\le1$ and $W|\beta|\ll\sqrt W$, so the discrepancy costs $O(W)$ in squared normalized shift norm, within \eqref{fillerspec}. This is the continuous-to-sampled main-term comparison used in the formal \texttt{short\_filler\_scaled\_model\_cutoff}. If the matching mode is absent, $q>R$ and the absolute size is $O(W\log(2q)/R)$, using $q/\ph(q)\ll1+\log q$ from the divisor expansion in Section~\ref{model}. For every nonmatching reduced mode with denominator $s\le R$ the distance after twisting is at least $1/(qs)-|\beta|$. Since $|\beta|\ll1/(q\sqrt W)$ and $R\asymp W^{1/4}$, the ratio $qR|\beta|$ tends to zero. For sufficiently large $W$ the distance is therefore at least $1/(2qR)$. Successive finite differences of the smooth sampled cutoff show that its exponential sum at circular distance $\gamma>0$ is $O_\nu(W(1+W\gamma)^{-\nu})$. Indeed each difference gains a factor $W^{-1}$, while the summation-by-parts identity divides by $|1-e(\gamma)|\gg\gamma$. There are $\ph(s)$ modes of coefficient magnitude at most $1/\ph(s)$, so the total nonmatching error is $O_\nu(WR(1+W/(qR))^{-\nu})$. Taking $\nu=3$, $q\le\sqrt W$ and $R\asymp W^{1/4}$ gives $O(W^{1/2})$, within the required root-mean-square budget. The second bound in \eqref{fillerspec} follows from Chebyshev's prime bound for $\lambda^2$ and the additive large sieve for the reduced modes of $V_R$ with spacing $R^{-2}$ and squared coefficient sum $O(1+\log R)$. These estimates require only the analytic tiers at the indicated quotient and filler scales.

Set $M=4W$, $\alpha_i=i/M$ for $0\le i<M$, and
\[
 P_i(y)=W^{-1}\sum_{m\in J_y}A(m)e(\alpha_i m),\qquad
 Q_i(y)=W^{-1}\sum_f\Delta_y(f)e(\alpha_i f),
 \quad b_i=\avg{|Q_i|^2}.
\]
By \eqref{fillerspec}, $\max_i b_i\ll L^2/\sqrt W$. Every nonzero sampled cutoff value has $|f-U+y|<2W$, so distinct such integers are distinct modulo $M=4W$. Finite Parseval and the band-energy estimate in \eqref{fillerspec} imply $\sum_i b_i\ll L$. We next prove the weighted product estimate
\begin{equation}\label{matrix}
 \sum_i \avg{|P_i|^2}\,b_i\ll L^3/\sqrt W.
\end{equation}
Let $D_0(m)=\sum_{t\mid m,\,T<t\le3T/2}\lambda(t)$ and $d_0=\sum_t\lambda(t)/t=O(1)$. The actual nonnegative product coefficients obey $A(m)\le L D_0(m)$ and $\sum_m A(m)\ll Z$. On the prime-product support each $m$ has two prime factors counted with multiplicity, so also $A(m)\le 2L^2$. For
\[
 r_y(\beta)=W^{-1}\sum_{m\in J_y}(D_0(m)-d_0)e(\beta m)
\]
we have uniformly in $\beta$ that $\avg{|r_y(\beta)|^2}\ll L/W$. Indeed, expand each divisibility indicator into characters modulo its prime. Subtracting $d_0$ removes the zero character. The remaining translated reduced frequencies $\beta+a/t$ are distinct and separated by $\gg1/Z$. The starts $\lfloor y\rfloor$ range over $O(Z)$ consecutive integers and each has shift measure at most one. Complete residue orthogonality for the kernel of length $W<t$ gives squared kernel sum exactly $tW$ over its $t$ residues. Thus \eqref{ls} costs $O(Z)$ and the normalized coefficient energy is at most $W^{-1}\sum_t(\lambda(t))^2/t\ll L/W$.

Write $u_y=W^{-1}\sum_{m\in J_y}A(m)$. Incidence of each product in the moving windows yields $\avg{u_y}\ll1$. From $u_y\le L(d_0+|r_y(0)|)$, multiply by $u_y$, average and use Cauchy--Schwarz, obtaining $\avg{u_y^2}\ll L+L^3/W\ll L$.
For arbitrary fixed nonnegative weights $\rho_i$ with $\rho_{\max}=O(1)$ and $\sum_i\rho_i=O(\sqrt W/L)$, let
\[
 \mathcal E_y=\sum_i\rho_i|P_i(y)|^2,\qquad
 G_y(m)=\sum_i\rho_i\overline{P_i(y)}e(\alpha_i m).
\]
Then $\mathcal E_y=W^{-1}\sum_{m\in J_y}A(m)G_y(m)$. Weighted Cauchy--Schwarz with $A(m)\le LD_0(m)$ bounds $\mathcal E_y^2$ by $L u_y$ times $W^{-1}\sum_{m\in J_y}D_0(m)|G_y(m)|^2$. The constant $d_0$ part of the last sum costs $O(\rho_{\max}\mathcal E_y)$ by complete finite Parseval. The centered part costs at most
\[
 \mathcal E_y\left(\sum_{i,j}\rho_i\rho_j |r_y(\alpha_i-\alpha_j)|^2\right)^{1/2}
\]
by Cauchy--Schwarz in the two frequency indices. Divide by $\mathcal E_y$ when positive. The squared shift average of the displayed factor is $O((L/W)(\sum_i\rho_i)^2)=O(1/L)$. With $\avg{u_y^2}\ll L$ this gives $\avg{\mathcal E_y}\ll L$. Apply it to $\rho_i=b_i\sqrt W/L^2$ to obtain \eqref{matrix}. The weights are fixed for the entire shift integral.

For a set $S$ of distinct exceptional even targets with large surviving model, \eqref{designimp} implies $(A*\lambda)(n)=0$ on $S$. Hence
\[
 Z|S|\ll\abs{\sum_{n\in S,m}A(m)\Delta(n-m)}.
\]
Define $\widehat S_i=\sum_{n\in S}e(\alpha_i n)$. Every product in the support is counted for exactly $W$ units of shift, $[m-W,m)$, contained in $I$. The cutoff is identically one at the required differences on those shifts, even when $n=U$ or $U+W$. The support condition gives $|m+f-n|<3W<M$ for every contributing triple, so congruence modulo $M$ equals ordinary equality. Finite Fourier inversion and incidence give the exact convolution expression
\[
 \sum_{n\in S,m}A(m)\Delta(n-m)
 =\frac{ZW}{M}\sum_i\avg{P_iQ_i}\,\overline{\widehat S_i}.
\]
The target integers are distinct modulo $M$, and $\sum_i|\widehat S_i|^2=M|S|$. Cauchy--Schwarz in shift and frequency and \eqref{matrix} yield
\[
 |S|\ll\frac{W^2}{M}\frac{L^3}{\sqrt W}\ll\sqrt W L^3\le W/L^B,
\]
using $W\ge L^{6+2B}$. This estimate charges each exceptional target once. It does not require a probabilistic relation among the surviving products and the filler.

\section{Completion and endpoint count}\label{finish}
The common endpoint selected in Section~\ref{design} determines $A$ throughout the preceding estimates. Partition the even exceptional integers of a tile into the two cases where the surviving model is at most, or above, the fixed positive threshold. Equation~\eqref{low} and the last bound of Section~\ref{filler} respectively give at most $O_{a,B}(W/L^B)$ distinct targets. The numerical absorption conditions in the formal proof are $L^2(1+\log R)^2=o(j)$ and $L^6(1+\log R)^A L^B=O(j^4)$ for a fixed exponent $A$. Both follow from the strict parameter inequalities, together with $R\le W^{1/4}$. All other scale inequalities used above follow from polynomial growth versus fixed log powers as in \eqref{params}.

For any real $[U,U+Y]\subseteq[X,2X]$, cover by $\max(1,\lceil Y/W\rceil)$ closed intervals of length at most $W$, whose starts lie in $[X,2X]$. Any common endpoint may be counted in both adjacent upper bounds. For $Y=0$ use the singleton tile. Every distinct exceptional order is included, and summing gives at most $O_{a,B}((Y+W)/L^B)$. Since $W\le2L^{6+2B}$ eventually, this proves Theorem~\ref{main}.

\section{Scope, further extensions, and assurance}
\paragraph{Scope and further directions.} The principal checked theorem retains the Dirichlet GRH hypothesis as explained in Section~1 and concerns even orders only. The strict exponent range is the result of this fourth-moment argument. The estimates give an asymptotic statement; no practically useful numerical threshold $X_0$ is asserted. Further grouped-frequency refinements and higher moments have been considered independently, but are not claims of this manuscript. The CRT lemma also shows where a direct higher-moment approach loses efficiency: the grouped $s$-fold frequencies may have spacing $R^{-2s}$, exceeding the tile budget when $s>2$ at the present cutoff.

\paragraph{Research standard, status and verification.} The author uses the AI Assisted Mathematical Research Public Release Standard (AIM-R), version 2.6 \cite{aim}, as his own published research and verification protocol, with the organization and readability guide \cite{readability}. Theorem~\ref{main} and Lemmas~\ref{rescap} and~\ref{crt} meet the formal-proof route of AIM-R at their stated mathematical scope. This is the author's protocol classification. No journal referee or qualified human mathematical examination is recorded. The accompanying Research Assurance Record identifies their circumstances and assumptions. The principal declaration is \path{MOLS.Cluster.short_interval_fourth_from_GRH}; its mathematical hypothesis is Dirichlet GRH. The exact general fourth-moment declaration is \path{MOLS.Cluster.short_publication_general_fourth_moment}. These and the deleted-residue cap were rebuilt from their pinned sources with Lean 4.35.0 and Mathlib revision \texttt{56a005855ea17e0b0958f73ec801ae140b0a1679}. Codex conducted the guarded fresh Windows replay of all 374 local modules and a separate programmatic receipt audit. In fresh contexts reviewing the 21 December edition and its corrected successor, Claude reports two complete rebuilds of the same 374 sources on Linux, with matching source hashes and matching \texttt{.olean}, \texttt{.ir} and \texttt{.ir.sig} files for every module. The latter review also reports a separate \texttt{leanchecker} kernel replay of all 374 local modules. The transitive axiom lists use only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The reviews were fresh contexts of a contributing AI provider. The explicit formula, zero-count inputs and design construction are included in the local proof. The two separately verified publication lemmas are in the additive development; their specialized versions enter the principal proof. The full upstream GRH development lies outside the local replay.

\paragraph{AI assistance and actual human assessment.} The author directed the research and is responsible for the manuscript and corrections. GPT and Codex developed and audited the written arguments and contributed to formalization and integration. Claude supplied the common-weight and parent/window refinements and reviewed earlier proof components. Independent AI reviews examined the prescribed-interval theorem, the sharper cutoff, the uniform residue cap and the fourth-moment argument. Three fresh-context Claude assessments of the original and corrected versions reconstructed the key analytic and design arguments, checked formal statement correspondence, and supplied finite checks and source and kernel replay evidence. Their findings prompted the expanded proofs and clarified source provenance, review scope and reproduction instructions. No qualified human mathematical examination of the combined proof is recorded. A fresh blind ChatGPT (GPT-6.2) review of the preceding exact candidate reconstructed the main mathematics, inspected the formal statements and receipts, and performed finite checks. It found no major mathematical defect and proposed the clarifications incorporated here. The support report records the actual review and contribution scopes, including the absence of a fresh Lean run by that reviewer.

\paragraph{Tools and computational resources.} Lean verifies symbolic general implications, including the numerical growth estimates. Python supports source, artifact and receipt checking. The support archive also supplies exact finite checks of nine local seeds and eight parents, independent of the formal proof, including the combined zero-coordinate hole and the width-$r=h$ boundary. Claude reports further finite design checks during its fresh-context reviews. The decisive formal check uses the pinned Lean and Mathlib environment and no external AI inference during kernel verification.

\paragraph{Reproducibility and supporting material.} The accompanying version 1 support archive is \path{Mutually-orthogonal-Latin-squares-at-even-orders-in-prescribed-intervals-v1-Support.zip}. Begin with \path{README.md} and the \emph{Verification and Reproducibility Report}, \path{Verification_and_Reproducibility_Report.md}. The \href{./Mutually-orthogonal-Latin-squares-at-even-orders-in-prescribed-intervals-v1-Support.zip}{Theorem and hypothesis map} is at \path{Theorem_and_Hypothesis_Map.md}; the \href{./Mutually-orthogonal-Latin-squares-at-even-orders-in-prescribed-intervals-v1-Support.zip}{Lean rebuild instructions} are in \path{README.md} and use \path{prepare_public_replay_v2.py}. The archive includes the original local proof sources where redistribution is permitted, exact reconstruction instructions for the remaining sources, all source pins, the library supplements and the verified axiom evidence. The reconstruction verifies the source identities before a fresh compilation; the full build does not rely on precompiled local project objects.

\paragraph{Reuse and declarations.} The intended terms for original material under the author's control upon authorized release are \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0 Universal}. Third-party materials retain their applicable rights and attribution. See \path{THIRD_PARTY_NOTICES.md} in the supporting archive.

\paragraph{Comments and corrections.} Comments, questions and suggested corrections are welcome through the research feedback form at \url{https://tally.so/r/XxVr7O}. Please include the paper version and relevant statement or page when referring to a specific result. Released editions are preserved, and substantive corrections are linked to the versions they affect.

\paragraph{Acknowledgements.} Credit Samuel Korsky for the motivating parent designs and analytic framework, A. E. Brouwer and G. H. J. van Rees for weighted composition, Richard M. Wilson for the master construction, Atle Selberg and Karl Prachar for the short-interval variance method, Helmut Finner for the coordinatewise H\"older framework, and Levent Alp\"oge for the adapted explicit formula and local zero count. The prior contributions of Claude and GPT described above are part of the provenance of this extension.


\begin{thebibliography}{99}\small
\bibitem{Alpoge} L. Alp\"oge, announcement and Lean proof of RH and GRH for Dirichlet $L$-functions, developed with Claude (20 November 2026), \href{https://alpo.ge/remark.pdf}{original announcement and release}. For the analytic inputs, third-party mirror at pinned revision \texttt{54f24d40f22dda515b978dfacfb3164991d30317}: \href{https://github.com/tamnd/riemann-lean/blob/54f24d40f22dda515b978dfacfb3164991d30317/lean/src/Formalism/PeriodIntegrals/ExplicitFormulaCounts/ExplicitFormula.lean}{explicit-formula and zero-count theorems}; \href{https://github.com/tamnd/riemann-lean/blob/54f24d40f22dda515b978dfacfb3164991d30317/lean/src/Main.lean}{GRH declaration}.
\bibitem{aim} R. Barritz, \emph{AI Assisted Mathematical Research Public Release Standard}, v2.6, editorial edition 2 (2026), \href{https://doi.org/10.5281/zenodo.23844700}{doi:10.5281/zenodo.23844700}.
\bibitem{readability} R. Barritz, \emph{Organization and readability of mathematical papers prepared with AI}, version 1 (2026), \href{https://doi.org/10.5281/zenodo.23844043}{doi:10.5281/zenodo.23844043}.
\bibitem{BVR} A. E. Brouwer and G. H. J. van Rees, More mutually orthogonal Latin squares, \emph{Discrete Math.} 39 (1982), 263--281, \href{https://doi.org/10.1016/0012-365X(82)90149-2}{doi:10.1016/0012-365X(82)90149-2}.
\bibitem{Davenport} H. Davenport, \emph{Multiplicative Number Theory}, 3rd ed., revised by H. L. Montgomery, Springer, 2000, \href{https://link.springer.com/book/9780387950976}{publisher record}.
\bibitem{Finner} H. Finner, A generalization of H\"older's inequality and some probability inequalities, \emph{Ann. Probab.} 20 (1992), 1893--1901, \href{https://doi.org/10.1214/aop/1176989534}{doi:10.1214/aop/1176989534}.
\bibitem{GY} D. A. Goldston and C. Y. Y{\i}ld{\i}r{\i}m, Primes in short segments of arithmetic progressions, \emph{Canad. J. Math.} 50 (1998), 563--580, \href{https://doi.org/10.4153/CJM-1998-031-9}{doi:10.4153/CJM-1998-031-9}.
\bibitem{K} S. Korsky, \emph{Mutually Orthogonal Latin Squares Under GRH}, Hexagon v1, 1 December 2026, \href{https://hexagonmath.org/2612.00072v1}{hexagon:2612.00072v1}.
\bibitem{MV} H. L. Montgomery and R. C. Vaughan, The large sieve, \emph{Mathematika} 20 (1973), 119--134, \href{https://doi.org/10.1112/S0025579300004708}{doi:10.1112/S0025579300004708}.
\bibitem{MVT} H. L. Montgomery and R. C. Vaughan, \emph{Multiplicative Number Theory I: Classical Theory}, Cambridge University Press, 2007, Ch.~12, \href{https://doi.org/10.1017/CBO9780511618314.014}{publisher chapter}.
\bibitem{P} K. Prachar, Generalisation of a theorem of A. Selberg on primes in short intervals, in \emph{Topics in Number Theory}, Colloq. Math. Soc. J\'anos Bolyai 13 (Debrecen, 1974), North-Holland, 1976, 267--280. Attribution via \cite{GY}.
\bibitem{Rosin} C. D. Rosin, Improved lower bounds for mutually orthogonal Latin squares (MOLS) at 33 orders, preprint, 12 November 2026, \href{https://arxiv.org/abs/2611.16299v1}{arXiv:2611.16299v1}.
\bibitem{Sutherland} A. Sutherland, Verification files for the Lean proof of the Riemann Hypothesis, updated 27 November 2026, \href{https://math.mit.edu/~drew/grh/}{verification report}.
\bibitem{Selberg} A. Selberg, On the normal density of primes in small intervals, and the difference between consecutive primes, \emph{Ark. Mat. Naturvid.} 47 (1943), no.~6, 87--105. Historical attribution via \cite{GY,P}.
\bibitem{Wilson} R. M. Wilson, Concerning the number of mutually orthogonal Latin squares, \emph{Discrete Math.} 9 (1974), 181--198, \href{https://doi.org/10.1016/0012-365X(74)90148-4}{doi:10.1016/0012-365X(74)90148-4}.
\end{thebibliography}
\end{document}